\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{aliascnt}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{url}
\usepackage{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=green!35!black,
  urlcolor=blue!55!black,
  pdftitle={Exponential Periods and Factorial Moments},
  pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc},
  pdfsubject={Factorial moments, simplex exponential periods, radial asymptotics, characteristic-five certificates},
  pdfkeywords={factorial conjecture, exponential period, simplex, asymptotic limit, twisted de Rham remainder}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Lcal}{\mathcal L}

\title{Exponential Periods and Factorial Moments}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier: \texttt{b6048125\allowbreak{}30b3535b\allowbreak{}23d6dbb0\allowbreak{}f5abe32d\allowbreak{}1ed1a9de\allowbreak{}35fb4f7d\allowbreak{}04d62cff\allowbreak{}08ea19c8}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{center}
\small
\texttt{galizur@gmail.com}
\end{center}

\begin{abstract}
We relate factorial moments of complex polynomials to compact exponential
periods on simplices. An exact radial limit depends only on the highest two
homogeneous layers and tolerates arbitrary complex lower-degree terms.
We compute the first correction with an $O(m^{-2})$ remainder; it also
detects eventual nonvanishing when the leading period vanishes.
Using the linear comparison theorem of Paper V, we obtain explicit families
with eventually nonzero factorial moments in every dimension. One family
allows every nonzero algebraic phase parameter, with degree increasing with
dimension. A second family has degree four in every dimension; a
characteristic-five twisted-remainder argument supplies one parameter class
uniformly in the dimension. Exact coprimality calculations remove its
parameter exceptions through dimension 103.

A block-radial limit gives nonflat families with arbitrarily many active
angular variables and arbitrary lower-degree cross-block couplings. For a
coupled monomial in the angular variables, its limiting cube integral is
transcendental at every nonzero algebraic scale. We determine its linear
relations across algebraic scales. For the $q$th power of the product of
$d$ simplex coordinates, Salikhov's theorem gives algebraic independence
of the period and its derivatives through order $q(d-1)-1$. Algebraic
specialization of any hypothetical infinite set of zero moments extends
eventual nonvanishing to the indicated complex-parameter families, even
when their limiting period vanishes. The threshold may depend on the
parameters. In the paired and barycentric-product families the exceptional
real scale at odd order is unique and simple. We determine its asymptotic
location, prove stability under fixed real lower terms, and give an explicit
positivity cutoff on bounded real scale intervals for zero perturbation.
No unrestricted Factorial Conjecture or arbitrary-simplex nonvanishing
theorem is asserted.
\end{abstract}

\medskip
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 11J91; Secondary 13N10, 33E30, 41A60.
\tableofcontents

\section{Introduction and scope}
For $n\ge1$ define the factorial functional
\[
 \Lcal_n:\C[x_1,\ldots,x_n]\longrightarrow\C,
 \qquad \Lcal_n(x_1^{e_1}\cdots x_n^{e_n})=\prod_{i=1}^n e_i!.
\]
Equivalently,
\begin{equation}\label{eq:gamma-integral}
 \Lcal_n(f)=\int_{\R_{\ge0}^n} f(x)e^{-(x_1+\cdots+x_n)}\,dx.
\end{equation}
The Factorial Conjecture asks whether
$\Lcal_n(f^m)=0$ for all integers $m\ge1$ forces $f=0$; see
\cite{EssenWrightZhao,EdoEssen}. We say that a nonzero polynomial \emph{satisfies the FC
conclusion} when at least one of these moments is nonzero. This paper proves
that conclusion for structured families, not for all polynomials in any new
dimension. Section~\ref{sec:block} also records a Taylor-coefficient consequence
of a known consecutive-moment theorem.

The principal distinction is between three statements:
\[
 \text{eventually every moment is nonzero}
 \ \Longrightarrow\
 \text{infinitely many are nonzero}
 \ \Longrightarrow\
 \text{the FC conclusion}.
\]
A nonzero radial limit proves the first. Specializing the equations indexed
by a hypothetical infinite zero set also transfers the first statement
from algebraic to complex parameters. This stronger use of specialization
does not establish nonvanishing of the limiting period.

\paragraph{Results.}
Theorem~\ref{thm:radial} identifies the normalized radial limit.
Proposition~\ref{prop:first-correction} computes its first correction,
and Corollary~\ref{cor:integer-gamma} extends the limit to positive integer
Gamma weights.
Theorem~\ref{thm:odd-family} gives an all-dimensional family for every
algebraic scale, using an interior extremum and no critical-root separation.
Theorems~\ref{thm:modfive} and~\ref{thm:elliptic-family} give a quartic family
with a parameter class uniform in dimension. Proposition~\ref{prop:finite}
records the exact finite exception-free range. Theorem~\ref{thm:block-limit}
and Corollary~\ref{cor:block-family} give nonflat analogues.
Proposition~\ref{prop:cube-monomial} treats coupled angular monomials,
extending the squarefree case in van Rijn's working note \cite{VanRijnCoupled}.
Corollary~\ref{cor:simplex-powers} gives a family on a single simplex
using Salikhov's hypergeometric independence theorem. Finally,
Section~\ref{sec:complex} proves eventual nonvanishing for complex parameters
without claiming nonzero limiting periods at every transcendental scale.

\paragraph{Revision and related work.}
Version 3 determines the location of the real exceptional scales in
Theorem~\ref{thm:real-scales}. The finite computations accompanying it
bracket roots of the actual moment polynomials by exact rational arithmetic.

The November 2026 revision adds the first radial correction, positive integer
Gamma weights, and eventual nonvanishing at complex parameters to the
October manuscript. Specialization uses the moment equations indexed by
an infinite zero set. The December revision adds the cube and simplex
period results of Section~\ref{sec:block} to the deposited first version.
Long's separate two-variable paper \cite{LongFC2} treats arbitrary
bivariate polynomials, with its stated dependence on Paper~I in the flat
case; it is not an input here. Recent preprints of van Rijn \cite{VanRijn}
and Barez \cite{Barez} address, respectively, the Strong Factorial Conjecture
for univariate binomials and for the family
$X_1\cdots X_m(\mu_1X_1+\cdots+\mu_mX_m)$. We use Barez's window bound for the final observation in
Section~\ref{sec:block}.

\paragraph{Dependency.}
Our analytic limits and finite algebraic certificates are proved here.
The planar and elliptic constructions use the linear comparison theorem
and elliptic example of Paper V \cite{PaperV}, with the assumptions restated
in Section~\ref{sec:input}. The coupled cube and simplex constructions in
Section~\ref{sec:block} use Beukers and Salikhov directly. Products of individually nonzero periods below do
not require multicolumn algebraic independence or Paper IV.

Algebraic coefficients belong to $\Qbar$. Write
\[
 S=x_1+\cdots+x_n,\qquad
 \Delta_{n-1}=\{t_i\ge0:\ \textstyle\sum_i t_i=1\}.
\]
The measure $dt=dt_1\cdots dt_{n-1}$ is coordinate measure after eliminating
$t_n$; its volume is $1/(n-1)!$. A zero-dimensional simplex has mass one.
This normalization is used in every slicing and limit formula.

\section{A radial factorial-moment limit}
\begin{theorem}\label{thm:radial}
Let $n,D\ge1$ and
\[
 f=S^D+f_{D-1}+\cdots+f_0,
\]
where $f_j$ is homogeneous of degree $j$, with arbitrary complex
coefficients. Then
\begin{equation}\label{eq:radial-limit}
 \lim_{m\to\infty}\frac{\Lcal_n(f^m)}{\Gamma(Dm+n)}
 =\int_{\Delta_{n-1}}\exp\bigl(f_{D-1}(t)/D\bigr)\,dt.
\end{equation}
If the integral is nonzero, $\Lcal_n(f^m)\ne0$ for every sufficiently large
integer $m$.
\end{theorem}
\begin{proof}
Put $x_i=rt_i$ in \eqref{eq:gamma-integral}. The Jacobian is $r^{n-1}$.
Write $A_j(t)=f_{D-j}(t)$ and expand
\[
 f(rt)=r^D+A_1(t)r^{D-1}+\cdots+A_D(t).
\]
For a multi-index $\mathbf k=(k_1,\ldots,k_D)$ set
$K=\sum_j k_j$ and $J=\sum_j jk_j$. After radial integration the coefficient
of $\prod_j A_j(t)^{k_j}/k_j!$ in the normalized moment is
\[
 C_{m,\mathbf k}=
 \frac{m!}{(m-K)!}\frac{\Gamma(Dm-J+n)}{\Gamma(Dm+n)}
 \quad(K\le m),
\]
and it is zero for $K>m$. Since $K\le J\le DK\le Dm$, every denominator
factor is a positive integer. The first $K$ factors of the gamma ratio's
denominator dominate $m(m-1)\cdots(m-K+1)$, and the remaining factors are
at least one. Thus $0\le C_{m,\mathbf k}\le1$.
For fixed $\mathbf k$,
\[
 C_{m,\mathbf k}\sim D^{-J}m^{K-J}.
\]
Only $k_2=\cdots=k_D=0$ survive, and their sum is $e^{A_1(t)/D}$.
On the compact simplex the absolute terms are bounded by the summable
series $\prod_j\|A_j\|_\infty^{k_j}/k_j!$. Dominated summation, followed by
integration, proves \eqref{eq:radial-limit}. A sequence converging to a
nonzero complex number stays nonzero eventually.
\end{proof}

\begin{remark}\label{rem:scalars}
Adding $D\beta S^{D-1}$, $\beta\in\C$, to the displayed family multiplies
the limit by $e^\beta$. Multiplication of $f$ by $\lambda\ne0$ multiplies
its $m$th moment by $\lambda^m$. Both operations preserve the indicated
nonvanishing conclusions. No sign assumption on the coefficients of $f$
or on its lower layers is used.
\end{remark}

\begin{proposition}[The first radial correction]\label{prop:first-correction}
In Theorem~\ref{thm:radial}, suppose $D\ge2$, and put
$A=f_{D-1}|_{\Delta_{n-1}}$ and $B=f_{D-2}|_{\Delta_{n-1}}$. Then
\begin{equation}\label{eq:first-correction}
 \frac{\Lcal_n(f^m)}{\Gamma(Dm+n)}
 =I_0+\frac{I_1}{m}+O(m^{-2}),
\end{equation}
where
\[
 I_0=\int_{\Delta_{n-1}}e^{A/D}\,dt,\qquad
 I_1=\int_{\Delta_{n-1}}e^{A/D}
 \left(\frac{B}{D^2}-\frac{(D-1)A^2}{2D^3}
                    -\frac{(n-1)A}{D^2}\right)dt.
\]
The error is uniform when the coefficients of the homogeneous layers range
over a bounded set, with $n,D$ fixed. In particular, if $I_0=0$ and
$I_1\ne0$, every sufficiently large factorial moment is nonzero.
\end{proposition}
\begin{proof}
Use the coefficients $C_{m,\mathbf k}$ from the proof of
Theorem~\ref{thm:radial} and write $e=J-K$. Restrict first to
$K\le m^{1/8}$. Taylor expansion of the logarithms of the two falling
factorials, uniformly in this range, gives, for $\mathbf k=(k,0,\ldots,0)$,
\[
 C_{m,\mathbf k}=D^{-k}\left[
 1-\frac{(D-1)k(k-1)/2+(n-1)k}{Dm}
 +O\!\left(\frac{(1+k)^4}{m^2}\right)\right].
\]
For $e=1$ the only possibility is $\mathbf k=(k,1,0,\ldots,0)$, and
\[
 C_{m,\mathbf k}=\frac{D^{-(k+2)}}m
 \left[1+O\!\left(\frac{(1+k)^2}{m}\right)\right].
\]
For $e\ge2$, every denominator factor is at least $Dm/2$ for sufficiently
large $m$ in this range. Hence
\[
 0\le C_{m,\mathbf k}\le(2/D)^Jm^{-e}
 \le m^{-2}\max(1,2/D)^{DK}.
\]
All error terms are summable against
$\prod_j\|A_j\|_\infty^{k_j}/k_j!$. The discarded range
$K>m^{1/8}$ contributes less than every fixed negative power of $m$:
use $C_{m,\mathbf k}\le1$ and
\[
 \sum_{|\mathbf k|=K}\prod_j\frac{\|A_j\|_\infty^{k_j}}{k_j!}
 =\frac{(\sum_j\|A_j\|_\infty)^K}{K!}.
\]
The tails of the displayed approximating series, including their polynomial
factors in $k$, have the same property. Summing $e=0$ uses
$\sum k u^k/k!=ue^u$ and $\sum k(k-1)u^k/k!=u^2e^u$,
with $u=A/D$; summing $e=1$ gives $Be^{A/D}/(D^2m)$.
Integration gives the formula and the stated uniformity.
If $I_0=0$ and $I_1\ne0$, multiply \eqref{eq:first-correction} by $m$.
\end{proof}

\begin{example}[A vanishing leading period]\label{ex:zero-leading}
Let $n=D=2$ and
$f=(x_1+x_2)^2+4\pi i x_1$. With $t=t_1$, we have $A=4\pi i t$,
$B=0$, and
\[
 I_0=\int_0^1e^{2\pi i t}\,dt=0,\qquad
 I_1=\int_0^1e^{2\pi i t}(\pi^2t^2-\pi i t)\,dt
     =-\frac{\pi i}{2}.
\]
Thus $\Lcal_2(f^m)/\Gamma(2m+2)=-\pi i/(2m)+O(m^{-2})$.
This eventual nonvanishing is not detected by the leading limit alone.
The coefficients in this example are complex, not all algebraic.
\end{example}

\begin{corollary}[Positive integer Gamma weights]\label{cor:integer-gamma}
Let $\alpha_1,\ldots,\alpha_n$ be positive integers and
$a=\sum_i\alpha_i$. Define
$\Lcal_{\boldsymbol\alpha}(x^{\mathbf e})=\prod_i(\alpha_i)_{e_i}$,
where $(\alpha)_e=\Gamma(\alpha+e)/\Gamma(\alpha)$.
For $f$ as in Theorem~\ref{thm:radial},
\[
 \lim_{m\to\infty}
 \frac{\Lcal_{\boldsymbol\alpha}(f^m)}{\Gamma(Dm+a)}
 =\frac1{\prod_i\Gamma(\alpha_i)}
  \int_{\Delta_{n-1}} e^{f_{D-1}(t)/D}
                       \prod_i t_i^{\alpha_i-1}\,dt.
\]
For $D\ge2$ the first-correction formula also holds with $n$ replaced by
$a$ and with this weighted measure. Either nonvanishing criterion above
therefore applies to these weighted factorial moments.
\end{corollary}
\begin{proof}
Replace $x_i$ by a sum of $\alpha_i$ independent variables. For each monomial
the ordinary factorial functional of these $a$ variables gives
$e_i!\binom{e_i+\alpha_i-1}{\alpha_i-1}=(\alpha_i)_{e_i}$ on block $i$.
The top homogeneous part remains the $D$th power of the total sum.
Apply the radial limit and first correction in dimension $a$. Slicing its
simplex by the block sums gives the measure
$\prod_i t_i^{\alpha_i-1}dt/\prod_i(\alpha_i-1)!$, proving both assertions.
\end{proof}

\section{The exponential-period input}\label{sec:input}
For a real algebraic polynomial phase
\[
 q(X,Y)=\alpha X^a+\beta Y^b+q_<,
 \quad\gcd(a,b)=1,\quad a,b\ge2,
\]
assume lower weighted degree for $q_<$ and distinct nondegenerate critical
values. Paper V proves irreducibility of the polynomial twisted module.
For a positive polynomial domain with a strict interior phase minimum or
maximum relative to the specified faces, its linear comparison theorem
implies the following consequence:
\begin{equation}\label{eq:scalar-input}
 0\ne r\in\operatorname{span}_{\Qbar}
 \{X^iY^j:0\le i\le a-2,\ 0\le j\le b-2\}
 \quad\Longrightarrow\quad
 \int_T r e^{\xi q}\,dX\,dY\notin\Qbar
 \quad(\xi\in\Qbar^\times).
\end{equation}
More generally a nonzero \emph{specialized} twisted remainder suffices.
The detector may also be a saddle or the specified continuation of a density
germ. Critical-difference separation and boundary-field disjointness are not
needed for this linear conclusion. Its specialization uses Beukers'
Theorem~3.2 \cite{Beukers}; these stronger hypotheses are used only for
algebraic independence over the boundary field in Paper V.

For the elliptic phase used below, Paper V's continued-density example
provides the same conclusion on the fixed triangle even though its real
saddle is outside that triangle. Only the specified faces are used. The
stronger elliptic independence theorem also implies transcendence over
their value field when the interior remainder is nonzero, but absolute
nonvanishing is sufficient for all moment arguments here.

\section{Every algebraic scale in every dimension}
Fix $n\ge3$ and choose odd $a\ge\max(3,n-1)$. Put
\[
 q_a(X,Y)=X^a-aX+Y^2,
 \qquad T=\{0\le X\le2,\ |Y|\le1-X/2\}.
\]
Its critical points satisfy $X^{a-1}=1$, $Y=0$, and their values
$-(a-1)X$ are distinct. On $T$ the minimum is uniquely attained at $(1,0)$,
strictly below every boundary value. Thus \eqref{eq:scalar-input} applies to
$X^{n-3}$, whose exponent is at most $a-2$.

\begin{theorem}\label{thm:odd-family}
Let $\sigma=x_3+\cdots+x_n$, $D\ge a+1$, $\xi\in\Qbar^\times$, and
$\deg R\le D-2$, with arbitrary complex coefficients in $R$. Define
\begin{align}\label{eq:odd-family}
 f={}&S^D+D\xi\bigl(
 2^a\sigma^a S^{D-1-a}
 -2a\sigma S^{D-2}
 +(x_2-x_1)^2 S^{D-3}\bigr)+R.
\end{align}
Then
\[
 \lim_{m\to\infty}\frac{\Lcal_n(f^m)}{\Gamma(Dm+n)}
 =\frac{1}{2^{n-1}(n-3)!}
   \int_T X^{n-3}e^{\xi q_a(X,Y)}\,dX\,dY\ne0.
\]
Consequently every such $f$ has eventually nonzero factorial moments.
At $\xi=0$ the same conclusion holds with limit $1/(n-1)!$.
\end{theorem}
\begin{proof}
Write $u=t_1$, $v=t_2$. Integrating the remaining $n-2$ simplex coordinates
gives the weight $(1-u-v)^{n-3}/(n-3)!$ on
$u,v\ge0$, $u+v\le1$. The affine map
\[
 X=2(1-u-v),\qquad Y=v-u
\]
has absolute Jacobian four and maps this triangle onto $T$. Thus
\begin{align*}
 &\int_{\Delta_{n-1}}
   e^{\xi q_a(2\sum_{j\ge3}t_j,t_2-t_1)}\,dt\\
 &\hspace{1cm}=
 \frac{1}{2^{n-1}(n-3)!}\int_T X^{n-3}e^{\xi q_a(X,Y)}\,dX\,dY.
\end{align*}
The homogeneous layer of degree $D-1$ in \eqref{eq:odd-family}, divided by
$D$ on $S=1$, is exactly this phase. Apply Theorem~\ref{thm:radial} and
\eqref{eq:scalar-input}. At zero the integrand is one.
\end{proof}

For $a\ge5$ the critical values contain two different opposite pairs,
so ordered critical differences are not separated. This family therefore
uses the weaker linear theorem, not the full-independence theorem disguised
as a scalar corollary. The price of allowing every algebraic scale uniformly
is increasing degree as $n$ increases.

\section{A characteristic-five theorem for the elliptic family}
Take
\[
 q(X,Y)=Y^2-X^3+3X,
 \quad T=\operatorname{conv}\{(-\tfrac12,-1),(\tfrac12,0),(-\tfrac12,1)\},
 \quad \ell=\frac{1-2X-2Y}{4}.
\]
The form $\ell$ is a barycentric coordinate on this triangle. Put
\[
 J_k(z)=\int_T\ell^k e^{zq}\,dX\,dY,
 \qquad M_0=\int_Te^{zq},\qquad M_1=\int_TXe^{zq}.
\]
For $h=1/z$ the twisted operators are
\[
 D_X=h\partial_X+3(1-X^2),\qquad D_Y=h\partial_Y+2Y.
\]
Their additive quotient has basis $1,X$ over $\Z[1/6,h]$. Write
$N_h(r)=a_r(h)+b_r(h)X$ for the unique remainder. The reductions are
\begin{align}
 [X^uY^v]&=[X^{u-2}Y^v]+\frac{h(u-2)}3[X^{u-3}Y^v]
 &&(u\ge2),\label{eq:x-reduction}\\
 [X^uY^v]&=-\frac{h(v-1)}2[X^uY^{v-2}]
 &&(v\ge1),\label{eq:y-reduction}
\end{align}
where zero-coefficient terms are omitted. In particular odd $Y$ powers
reduce to zero. The two reductions commute, and their leading coefficients
are units; the resulting normal form remains free after reduction modulo
five. This is an additive quotient by twisted derivatives, \emph{not} a
quotient algebra.

Set $a_k=a_{\ell^k}$, $b_k=b_{\ell^k}$. Literal Stokes gives
\begin{equation}\label{eq:elliptic-remainder}
 J_k(\xi)=a_k(1/\xi)M_0(\xi)+b_k(1/\xi)M_1(\xi)+B_k(\xi),
\end{equation}
where $B_k(\xi)$ is in the fixed boundary span. A nonzero remainder vector
therefore implies $J_k(\xi)\ne0$ by Paper V.

\begin{theorem}[Uniform nonexactness in characteristic five]\label{thm:modfive}
Let $\xi\in\Qbar^\times$. Suppose that at some nonarchimedean place above five,
\begin{equation}\label{eq:valuation-condition}
 v(\xi)\le0.
\end{equation}
Then $(a_k(1/\xi),b_k(1/\xi))\ne(0,0)$ and $J_k(\xi)\ne0$ for every
integer $k\ge0$.
\end{theorem}
\begin{proof}
In characteristic five, multiplication by $\ell^5$ commutes with both
twisted operators because its two partial derivatives vanish. Unlike
multiplication by $\ell$, it descends to the additive quotient. In the basis
$1,X$, reductions \eqref{eq:x-reduction}--\eqref{eq:y-reduction} give
\[
 A(h)=\begin{pmatrix}h-1&2h^2+2\\2&-h-1\end{pmatrix},
 \qquad \det A(h)=2\quad\text{in }\mathbb F_5[h].
\]
For $v_k=(a_k,b_k)^T$ modulo five the first five vectors are
\begin{align*}
 v_0&=(1,0)^T,&v_1&=(-1,2)^T,&v_2&=(-2h,1)^T,\\
 v_3&=(2h+2,-2h-1)^T,&v_4&=(2h^2+h+1,2h)^T.
\end{align*}
Each is nonzero at every specialization over every extension of
$\mathbb F_5$. For $v_3$ its coordinates sum to one; for $v_4$, the first
plus $(2-h)$ times the second is one modulo five. For $k=5b+r$, $0\le r<5$,
\[
 v_k(h)=A(h)^b v_r(h).
\]
Invertibility proves the assertion for every exponent in characteristic
five. No extrapolation from a finite scan is involved.

Choose a number field containing $\xi$ and the stated valuation. Its element
$h=1/\xi$ is integral at that place, as are the remainder coefficients.
If both specialized coefficients were zero, reduction in the residue field
would contradict the preceding identity. Finally apply
\eqref{eq:elliptic-remainder} and the scalar comparison input.
\end{proof}

Examples include $\xi=i$, $101i$, and $Ni$ for any integer $N$ not divisible
by five. Thus the result includes arbitrarily large purely imaginary phases;
it is not limited to a small-oscillation positivity range.

\section{Degree four in every dimension}
Define the cubic homogeneous polynomial
\begin{equation}\label{eq:Hn}
 H_n=S(x_1+2x_2-S)^2-(x_1-S/2)^3+3S^2(x_1-S/2).
\end{equation}
\begin{theorem}\label{thm:elliptic-family}
Let $n\ge3$, $D\ge4$, and let $\xi\in\Qbar^\times$ satisfy
\eqref{eq:valuation-condition}. For any complex polynomial $R$ of degree at
most $D-2$, put
\begin{equation}\label{eq:elliptic-family}
 f=S^D+D\xi S^{D-4}H_n+R.
\end{equation}
Then
\begin{equation}\label{eq:elliptic-limit}
 \lim_{m\to\infty}\frac{\Lcal_n(f^m)}{\Gamma(Dm+n)}
 =\frac{J_{n-3}(\xi)}{2(n-3)!}\ne0.
\end{equation}
In particular $D=4$ and the same $\xi=101i$ work in every dimension.
\end{theorem}
\begin{proof}
Write $Q(u,v)=q(u-1/2,u+2v-1)$, so $H_n=S^3Q(x_1/S,x_2/S)$.
Simplex slicing gives
\[
 \int_{\Delta_{n-1}}e^{\xi Q(t_1,t_2)}\,dt
 =\frac1{(n-3)!}\int_{u,v\ge0,\,u+v\le1}
 (1-u-v)^{n-3}e^{\xi Q(u,v)}\,du\,dv.
\]
The map $(X,Y)=(u-1/2,u+2v-1)$ has positive Jacobian two, maps the standard
triangle onto $T$, and takes $1-u-v$ to $\ell$. This gives the right side of
\eqref{eq:elliptic-limit}. Theorem~\ref{thm:radial} supplies the limit and
Theorem~\ref{thm:modfive} makes it nonzero.
\end{proof}

For example
\[
 f=S^4+404i\bigl(S(x_1+2x_2-S)^2-(x_1-S/2)^3
                   +3S^2(x_1-S/2)\bigr)+R_{\le2}
\]
has eventually nonzero factorial moments for every $n\ge3$. The quadratic
perturbation may involve every variable with arbitrary complex coefficients.
These are not merely polynomials in three variables with unused coordinates
adjoined.

\section{Finite exceptions and an exact recurrence}\label{sec:exceptions}
For a fixed exponent define
\[
 E_k=\{\xi\in\Qbar^\times:a_k(1/\xi)=b_k(1/\xi)=0\}.
\]
This is finite. At $h=0$ the quotient is reduction modulo $X^2-1,Y$, and
$\ell(1,0)=-1/4$, $\ell(-1,0)=3/4$; hence its remainder vector is not
identically zero for any exponent. Every parameter outside $E_k$ has a
nonzero specialized remainder, whether or not it satisfies the valuation
test. Any member of $E_k$ must be strictly divisible by five at every place
above five. Membership in $E_k$ only defeats this interior-remainder
certificate: it does not prove $J_k(\xi)=0$.

\begin{proposition}[Integer recurrence]\label{prop:recurrence}
Set
\[
 W_k(t)=4^k(a_k(3t),b_k(3t)),\quad W_0=(1,0),\quad W_1=(1,-2).
\]
Its coordinates are in $\Z[t]$, and
\begin{align}\label{eq:recurrence}
 W_{k+2}={}&2W_{k+1}+[3-6(2k+1)t]W_k\\
 &+4ktW_{k-1}-36k(k-1)t^2W_{k-2},\nonumber
\end{align}
with every zero-prefactor term omitted.
\end{proposition}
\begin{proof}
Work coefficientwise in the formal series
$F(s)=N_h(e^{s\ell})$. Twisted integration by parts gives
\[
 N_h(Ye^{s\ell})=\frac{hs}{4}F,\quad
 N_h(X^2e^{s\ell})=(1-hs/6)F,\quad
 N_h(Y^2e^{s\ell})=(h^2s^2/16-h/2)F.
\]
Also $N_h(XYe^{s\ell})=(hs/4)N_h(Xe^{s\ell})$ and
$N_h(Xe^{s\ell})=(1/2-hs/4)F-2F'$. Substituting into $F''$ yields
\[
 F''=(\tfrac12-\tfrac{hs}{4})F'
 +(\tfrac3{16}-\tfrac h8+\tfrac{hs}{48}-\tfrac{h^2s^2}{64})F.
\]
Equate exponential-generating coefficients, put $h=3t$, and multiply by
$4^{k+2}$. This is \eqref{eq:recurrence}; integrality follows by induction.
\end{proof}

\begin{proposition}[Finite exact verification]\label{prop:finite}
For $0\le k\le100$ the two coordinates of $W_k$ have gcd one over $\Q[t]$.
Thus $E_k=\varnothing$ in this range. Consequently
Theorem~\ref{thm:elliptic-family} holds for every nonzero algebraic $\xi$
when $3\le n\le103$. At $\xi=0$ its limit is the simplex volume.
\end{proposition}
\begin{proof}
The supplied script constructs \eqref{eq:recurrence} in exact integer
polynomial arithmetic and performs the 101 Euclidean gcd computations.
All gcd degrees are zero; the maximum coordinate degree is 50. It also
compares the recurrence against independent monomial Stokes reduction
through $k=12$. The recurrence was proved above, so the gcd calculation is
a finite reproducible certificate for exactly the stated range. A constant
gcd excludes simultaneous roots over $\C$, giving the consequence.
\end{proof}

No uniform coprimality assertion for every $k$ is inferred from this test.
The all-exponent theorem is instead the characteristic-five argument of
Theorem~\ref{thm:modfive}.

\section{Block-radial limits and nonflat families}\label{sec:block}
Partition the variables into nonempty blocks of sizes $n_j$, $1\le j\le r$,
and let $S_j$ denote their sums. Fix integers $d_j\ge1$, and put
\[
 F_0=\prod_{j=1}^r S_j^{d_j},\qquad D=\sum_jd_j,\qquad
 C_d=\prod_jd_j^{d_j}.
\]
A block angular variable $t^{(j)}$ belongs to $\Delta_{n_j-1}$.

\begin{theorem}[Block-radial limit]\label{thm:block-limit}
For a homogeneous $G$ of degree $D-1$ and $\deg R\le D-2$, both with
arbitrary complex coefficients, let $f=F_0+G+R$. Then
\begin{equation}\label{eq:block-limit}
 \lim_{m\to\infty}\frac{\Lcal_n(f^m)}{\prod_j\Gamma(d_jm+n_j)}
 =\int_{\prod_j\Delta_{n_j-1}}
  \exp\!\left(\frac{G(d_1t^{(1)},\ldots,d_rt^{(r)})}{C_d}\right)
  \prod_jdt^{(j)}.
\end{equation}
A nonzero integral again gives eventual nonvanishing.
\end{theorem}
\begin{proof}
Use block polar coordinates $x^{(j)}=s_jt^{(j)}$, whose Jacobian is
$\prod_js_j^{n_j-1}$, and set $s_j=mu_j$. On a fixed compact neighborhood
$V$ of $d=(d_1,\ldots,d_r)$ inside the positive orthant,
\[
 m^{-D}f(mu_1t^{(1)},\ldots,mu_rt^{(r)})
 =\prod_ju_j^{d_j}\left(1+\frac{G(u_1t^{(1)},\ldots,u_rt^{(r)})}
 {m\prod_ju_j^{d_j}}+O(m^{-2})\right),
\]
uniformly in $u\in V$ and the angular variables. Raising the relative
factor to the $m$th power converges uniformly to the corresponding
exponential. Independent gamma random variables of shapes $d_jm+n_j$,
after division by $m$, converge in probability to $d_j$ (their means are
$d_j+n_j/m$ and variances are $d_j/m+n_j/m^2$). Thus the part on $V$ has
the required limit.

We must control the complement without dividing by $F_0$ near a coordinate
boundary. Put $U=\sum_ju_j$ and
\[
 H_m(u,t)=e^{-U}\bigl|m^{-D}f(mu_1t^{(1)},\ldots,mu_rt^{(r)})\bigr|.
\]
On every compact radial set, including its coordinate boundary,
$H_m$ converges uniformly to
$H_0(u)=e^{-U}\prod_ju_j^{d_j}$. This function has a unique global maximum
$M=e^{-D}C_d$ at $d$, and vanishes at the coordinate boundary. Hence on a
compact complement of $V$ its maximum is at most $M e^{-\eta}$ for some
$\eta>0$, for all sufficiently large $m$.

Uniformly for $m\ge1$ there is a constant $C$ with
$H_m\le C e^{-U}(1+U)^D$. For sufficiently large $U$ this is bounded by
$M e^{-\eta}e^{-U/2}$. The resulting tail integral of
$H_m^m\prod_ju_j^{n_j-1}$ is at most a constant times
$M^m e^{-\eta m}m^{-n}$, where $n=\sum_jn_j$.
By Stirling's formula the normalization
$\prod_j\Gamma(d_jm+n_j)/m^{Dm+n}$ is $M^m$ times a nonzero constant and
$m^{-r/2}(1+o(1))$. Both complementary regions are therefore exponentially
negligible after normalization. This proves the limit and justifies the
local gamma argument without an unsafe denominator estimate on the boundary.
\end{proof}

\begin{corollary}[Several active angular blocks]\label{cor:block-family}
For each block choose a polynomial $Q_j$ of degree $a_j\le d_j-1$ and a
scale $\xi_j$ such that
\[
 I_j=\int_{\Delta_{n_j-1}}e^{\xi_jQ_j(t)}\,dt\ne0.
\]
Let $\widetilde Q_j(x^{(j)})=S_j^{a_j}Q_j(x^{(j)}/S_j)$, and set
\[
 G=\sum_j d_j\xi_j\left(\prod_{l\ne j}S_l^{d_l}\right)
 S_j^{d_j-1-a_j}\widetilde Q_j(x^{(j)}).
\]
For every $\deg R\le D-2$, the polynomial $f=F_0+G+R$ has limiting ratio
$\prod_jI_j\ne0$ in \eqref{eq:block-limit}. In particular the odd-degree and
elliptic constructions may be assigned independently to arbitrarily many
blocks. Inactive singleton blocks contribute mass one.
\end{corollary}
\begin{proof}
At $x^{(j)}=d_jt^{(j)}$, the quotient $G/C_d$ is
$\sum_j\xi_jQ_j(t^{(j)})$. The integral in \eqref{eq:block-limit} factors.
\end{proof}

For $r\ge2$ the top $F_0$ is nonflat. The lower layers $R$ allow arbitrary
cross-block couplings. A monomial coupling in the degree-$(D-1)$ layer
gives a single cube integral.

\begin{proposition}[A coupled monomial phase]\label{prop:cube-monomial}
Let $r\ge1$ and let $a_1,\ldots,a_r$ be positive integers. Then
\[
 \Phi_{\mathbf a}(z)=\int_{[0,1]^r}
       \exp\!\left(z\prod_{i=1}^r u_i^{a_i}\right)du
\]
equals one at zero and is transcendental at every $\xi\in\Qbar^\times$.
More generally, for any finite list of exponent tuples (of possibly
different lengths) and $c_{\mathbf a}\in\Qbar$,
\[
 \sum_{\mathbf a}c_{\mathbf a}\Phi_{\mathbf a}(\xi)\in\Qbar
 \quad\Longleftrightarrow\quad
 \sum_{\mathbf a}\frac{c_{\mathbf a}}{\prod_i(1+a_i T)}=0
 \quad\text{in }\Qbar(T).
\]
In this case the value on the left is zero.
\end{proposition}

\begin{proof}
Van Rijn \cite[Sections 2--3]{VanRijnCoupled} proves the squarefree
case $a_1=\cdots=a_r=1$ and uses rational Taylor coefficients and
partial fractions to decide values with polynomial markers in that case.
For a fixed nonintegral rational $b$, Shidlovskii already proves algebraic
independence of $e^\xi,H_{b,1}(\xi),\ldots,H_{b,m}(\xi)$ for all $m$
\cite[Ch.~7, \S3]{Shidlovskii}, as stated in \cite[\S9]{Boyadzhiev}.
For arbitrary powers the normalized Taylor coefficients are
$k![z^k]\Phi_{\mathbf a}=\prod_i(a_i k+1)^{-1}$ by integration.
Partial fractions in $k$ therefore express $\Phi_{\mathbf a}$ as a
rational linear combination of the polyexponentials \cite{Boyadzhiev}
\[
 H_{b,j}(z)=\sum_{k\ge0}\frac{z^k}{k!(k+b)^j},
 \qquad b\in\{1/a_i\},\quad 1\le j\le m_b,
\]
where $m_b$ is the multiplicity of $b$. Each highest pole has nonzero
coefficient. Since $H_{1,1}=(e^z-1)/z$, omit that function and include
$1,e^z$ in the list.

The resulting list is linearly independent over $\C(z)$. In a putative
relation clear denominators. For all sufficiently large $k$, the
coefficient of $z^k/k!$ from a term $z^\ell H_{b,j}$ is
\[
 \frac{k(k-1)\cdots(k-\ell+1)}{(k-\ell+b)^j}.
\]
The relation is thus a rational identity in $k$, with a polynomial
contribution from the multiples of $e^z$. Distinct pairs $(\ell,b)$
give distinct possible poles $\ell-b$, since $0<b\le1$. At each pair
with a nonzero coefficient, take the largest $j$. Its pole cannot cancel.
For $b<1$ the numerator is nonzero there. For $b=1$ it has at most a
simple zero, and the retained indices have $j\ge2$. Only $1,e^z$ remain,
and these are independent.

These functions are $E$-functions. For $b=v/w$ in lowest terms, common
denominators of their normalized coefficients through $k=N$ divide
$\operatorname{lcm}(1,\ldots,wN+v)^j$, which grows at most exponentially.
The coefficients are rational and bounded for fixed $b,j$. The equations
$(z\partial_z+b)H_{b,j}=H_{b,j-1}$, with $H_{b,0}=e^z$, give a
linear system for the list whose only possible finite pole is zero,
also after substituting for $H_{1,1}$. Beukers' linear lifting theorem
\cite[Theorem~3.2]{Beukers} gives linear independence of its values
over $\Qbar$ at every $\xi\in\Qbar^\times$.
For a finite list take the union of the $b$'s and the largest
multiplicity at each pole. The partial fractions of its combined
rational function give the coefficients in this common basis. An
algebraic value forces each coefficient to vanish, including that of
$H_{1,1}(\xi)=(e^\xi-1)/\xi$ by independence of $e^\xi$ and $1$ with
the other entries. Conversely the zero rational function gives zero at
every Taylor order. A single tuple has nonzero rational function.
\end{proof}

\begin{corollary}[Several scales and marked cube integrals]\label{cor:cube-scales}
For rational $a_i\ge1$, Proposition~\ref{prop:cube-monomial} holds.
For finitely many distinct scales $\lambda\in\Qbar^\times$ and algebraic
coefficients $c_{\lambda,\mathbf a}$, the sum
$\sum_{\lambda,\mathbf a}c_{\lambda,\mathbf a}\Phi_{\mathbf a}(\lambda)$
is algebraic precisely when
\[
 \sum_{\mathbf a}c_{\lambda,\mathbf a}\prod_i(1+a_iT)^{-1}=0
 \qquad\text{for each }\lambda .
\]
Its value is then zero.

More generally, let the coordinates have independent probability densities
$\rho_i u_i^{\rho_i-1}$ on $[0,1]$, with $\rho_i,a_i\in\Q_{>0}$.
For any polynomial marker $M$ over $\Qbar$, the procedure below decides
whether any finite algebraic linear combination of the marked periods
$\mathbb E[M(U)\exp(\lambda\prod_i U_i^{a_i})]$ is algebraic and
returns its value in that case.
\end{corollary}
\begin{proof}
Form a common basis of the functions from the preceding proof evaluated
at $\lambda z$, with a single constant $1$. To see functional independence,
clear denominators as before. The large Taylor orders give
$\sum_\lambda\lambda^k R_\lambda(k)=0$ with $R_\lambda$ rational.
Clearing a common denominator gives polynomial coefficients $p_\lambda$.
Write $E$ for forward shift in $k$. If all polynomial degrees are at most
$h$, applying $\prod_{\mu\ne\lambda}(E-\mu)^{h+1}$ kills the other
terms. On $\lambda^k p_\lambda(k)$ each factor $E-\mu$ preserves the
degree and multiplies the leading coefficient by $\lambda-\mu$ after
factoring out $\lambda^k$. Thus every $R_\lambda$ vanishes. Within each
scale the pole argument of Proposition~\ref{prop:cube-monomial} applies
unchanged. Beukers' theorem at $z=1$ now gives independence of the values.

For a marker monomial $u^\nu$ the normalized coefficients before scaling
are $\prod_i\rho_i/(\rho_i+\nu_i+a_i k)$. Take partial fractions for the
sum of these rational functions with the marker coefficients. Each positive
rational pole shift can be reduced into $(0,1]$ by
\[
 wH_{b+1,j}(w)=H_{b,j-1}(w)-bH_{b,j}(w),\qquad H_{b,0}(w)=e^w,
\]
which follows termwise. Eliminate $H_{1,1}$ as above and evaluate at
$w=\lambda$. All resulting coefficients are algebraic. The combination
is algebraic precisely when all nonconstant basis coefficients vanish,
in which case its constant coefficient is the answer. For the unmarked
uniform case with $a_i\ge1$, the shifts $1/a_i$ already lie in $(0,1]$,
giving the stated rational identities at each scale.
\end{proof}

For example $\Phi_{(1,2)}=2\Phi_{(2)}-\Phi_{(1)}$ identically.
Below the bound $a_i\ge1$ a nonzero algebraic unmarked value is possible:
$\int_0^1\exp(\sqrt u)\,du=2\int_0^1 v e^v\,dv=2$.

For a factorial application take disjoint pairs $(X_j,Y_j)$,
$S_j=X_j+Y_j$, $d_1=a_1+1$, $d_j=a_j$ for $j>1$, and $D=\sum_jd_j$.
For the polynomial
\[
 f_\xi=\prod_j S_j^{d_j}
       +d_1\xi\prod_j X_j^{a_j}+R,\qquad \deg R\le D-2,
\]
the exponent in \eqref{eq:block-limit} is $\xi\prod_j u_j^{a_j}$, with
$u_j=X_j/S_j$ the angular coordinate in the $j$th pair. Each angular
measure is uniform on $[0,1]$. Thus the limit is $\Phi_{\mathbf a}(\xi)$.
For algebraic $\xi$ every sufficiently large factorial moment survives.
Lemma~\ref{lem:specialization}, applied with the powers fixed and $\xi,R$
as affine parameters, gives eventual nonvanishing for every complex
$\xi,R$. The threshold may depend on the member. As van Rijn observes,
$\Phi_{(1)}(2\pi i)=0$.

\subsection{Products of barycentric coordinates on a single simplex}
Let $T$ have the Dirichlet probability law with positive rational
parameters $\beta_1,\ldots,\beta_d$, $d\ge2$. For positive integers
$a_i$, write $A=\sum_i a_i$, $\beta=\sum_i\beta_i$,
$c=\prod_i a_i^{a_i}/A^A$ and
$\Psi(z)=\mathbb E\exp(z\prod_iT_i^{a_i})$.
Construct two multisets, counting multiplicities,
\[
 U=\bigsqcup_{i=1}^d\{(\beta_i+h)/a_i:0\le h<a_i\},\qquad
 V=\{1\}\sqcup\{(\beta+h)/A:0\le h<A\},
\]
where $h$ is integral. Cancel all identical pairs between $U$ and $V$
and denote the residual multisets by $U',V'$. Put $m=|V'|=|U'|+1$.

\begin{proposition}[Dirichlet monomials and Salikhov's criterion]\label{prop:dirichlet-product}
If $v-u\notin\Z$ for every $u\in U'$ and $v\in V'$, then for
every $\xi\in\Qbar^\times$ the $m$ numbers
$\Psi(\xi),\Psi'(\xi),\ldots,\Psi^{(m-1)}(\xi)$ are algebraically
independent over $\Qbar$.
\end{proposition}
\begin{proof}
With $(x)_n=x(x+1)\cdots(x+n-1)$ and $(x)_0=1$, the Dirichlet moment
formula and grouping factors by residue class give
\[
 [z^k]\Psi=\frac{\prod_i(\beta_i)_{a_i k}}{k!(\beta)_{Ak}}
 =c^k\frac{\prod_{u\in U'}(u)_k}{\prod_{v\in V'}(v)_k}.
\]
This is $\varphi(cz)$ in Salikhov's equation~(1) \cite{Salikhov}, with
$t=1$, $l=m-1$, upper parameters $\nu=u$ and shifts $\lambda=v-1$.
All $u,v$ are positive rational numbers. The difference condition of
his Theorem~1 is exactly the displayed hypothesis and $t=1$ has no
divisor greater than one. Apply that theorem at $c\xi$. Rescaling each
derivative by $c^j$ preserves algebraic independence, as does extending
the base field from $\Q$ to $\Qbar$.
\end{proof}

\begin{corollary}[Powers of the barycentric product]\label{cor:simplex-powers}
For $q\ge1$ integral let
\[
 B_{d,q}(z)=\int_{\Delta_{d-1}}\exp\!\left(z(t_1\cdots t_d)^q\right)\,dt .
\]
At every $\xi\in\Qbar^\times$, its derivatives of orders $0$ through
$q(d-1)-1$ are algebraically independent over $\Qbar$.
For every fixed $\xi\in\C$ and polynomial $R$ over $\C$ of degree
at most $dq-1$, the polynomial
\[
 S^{dq+1}+(dq+1)\xi(x_1\cdots x_d)^q+R
\]
has only finitely many zero positive factorial moments.
\end{corollary}
\begin{proof}
In Proposition~\ref{prop:dirichlet-product} put $\beta_i=1$ and $a_i=q$.
Then $\Psi=(d-1)!\,B_{d,q}$ and $c=d^{-dq}$. Each $j/q$,
$1\le j\le q$, occurs $d$ times in $U$ and once in the second part
of $V$. Cancel those $q$ pairs and one further pair at $1$ for $k!$.
The remaining $q(d-1)$ denominator parameters have the form
$(d+h)/(dq)$ with $0\le h<dq$ and $d\nmid h$.
None differs by an integer from any $j/q$. This gives the derivative
claim, including $d=2,q=1$ when $U'$ is empty.
Theorem~\ref{thm:radial} gives the limit $B_{d,q}(\xi)$ for the stated
polynomial. At zero it is $1/(d-1)!$, and elsewhere on $\Qbar$ it is
transcendental. Apply Lemma~\ref{lem:specialization} to the scale and
all coefficients of $R$ for the assertion over $\C$.
\end{proof}

\begin{corollary}[Dependence on the scale]\label{cor:moment-scales}
In the two displayed factorial families of this section, the one with
paired variables following Corollary~\ref{cor:cube-scales} and the one in
Corollary~\ref{cor:simplex-powers}, fix $R$ and put
$K=\Q(\text{coefficients of }R)$. If $\xi$ is transcendental over $K$,
every positive factorial moment is nonzero. For $R=0$ and every odd
$m\ge1$, there exists a negative real algebraic $\xi_m$ at which the
$m$th factorial moment vanishes. Thus no eventual threshold can be
uniform even over the negative real algebraic scales of either family.
\end{corollary}
\begin{proof}
Write $f_\xi=F_0+\xi G+R$. For each $m\ge1$, $\Lcal(f_\xi^m)$ is a
polynomial in $\xi$ over $K$ of degree exactly $m$. Its leading coefficient
is $\Lcal(G^m)>0$ because $G$ is a monomial with positive integer
coefficient. When $R=0$ the constant term $\Lcal(F_0^m)$ is also a
positive integer. For odd $m$ the polynomial therefore changes sign
between $-\infty$ and zero, and its coefficients are rational.
For example $\Lcal_2((x+y)^2+2\xi x)=6+2\xi$ vanishes at $-3$.
\end{proof}

The $q=1$ example also occurs on restricting
$F=(\prod_i x_i)\sum_i\mu_i x_i$ to the simplex with all $\mu_i=1$.
For general coefficients with $s>0$ nonzero entries, Barez's
Corollary~8.2 \cite{Barez} uses the bridge of Edo and van den Essen
\cite[Theorem~2.25]{EdoEssen} to give a nonzero factorial moment of $F$
in every $s$ consecutive positive degrees. For $P(z)=\int_{\Delta_{d-1}}
e^{zF(t)}\,dt$, radial integration gives
$P^{(k)}(0)=\Lcal_d(F^k)/\Gamma((d+1)k+d)$, so the same windows hold
for its Taylor coefficients. For example, $\mu=(1,-1)$ kills every odd
coefficient by symmetry and leaves every even coefficient positive.
The symmetric value theorem above comes from Salikhov. The window
theorem concerns the derivatives at zero.

\subsection{Effective measures for selected periods}
For the unmarked cube periods of Corollary~\ref{cor:cube-scales}, select a
finite list at distinct nonzero rational scales (allowing several functions
at each scale). Write $R_{\mathbf a}(T)=\prod_i(1+a_iT)^{-1}$ and
\[
 s=\sum_\lambda\dim_{\Q}\operatorname{span}_{\Q}
       \{R_{\mathbf a}(T):\mathbf a\text{ selected at }\lambda\}.
\]
The rational rank after adjoining $1$ is exactly $1+s$ by that corollary.
Thus a nonzero integer affine form in the selected periods has magnitude
at least $cH^{-s-\varepsilon}$ for every rational $\varepsilon>0$, with
computable $c>0$ and maximum coefficient height $H$. This is the selected-value
theorem of Chudnovsky, Fischler and Rivoal \cite[Theorem~2]{CFRsharp}
and its effective form for certified strict inputs \cite{EffectiveCFR}.
Indeed the divided coefficients at a rational scale are
$\lambda^n R_{\mathbf a}(n)$. The product of finitely many least common
multiples through $An+B$ and the denominator of $\lambda^n$ clear them through
order $n$ after fixing integer denominators of the $a_i$. They have geometric
growth, and the coefficient ratio gives a scalar differential equation.
The same argument applied to $k$ selected derivatives from
Corollary~\ref{cor:simplex-powers} at a nonzero rational argument gives
the exponent $\binom{k+l}{l}-1+\varepsilon$ for nonzero integer
polynomials of total degree at most $l$. Independence supplies the full
monomial rank. For the arithmetic bounds one can parametrize the simplex
by successive stick lengths in the unit cube. Integration of each monomial
gives a product of reciprocals of integers $\le An+B$, both before and
after inserting the fixed derivative amplitude.

\subsection{The real exceptional scales}\label{sec:real-scales}
Write the two families in Corollary~\ref{cor:moment-scales} as
$f_{-r}=F-brG+R$ with real $r$ (so $\xi=-r$) and $D=\deg F$.
For the barycentric-product family set
\[
 F=S^{dq+1},\quad G=(x_1\cdots x_d)^q,\quad b=dq+1,\quad
 \ell=d,\quad U=(t_1\cdots t_d)^q,\quad M=d^{-dq}
\]
with $d\ge2$, $q\ge1$ integral and $t$ uniform on the probability simplex.
For the paired family with positive integer $a_j$ set
\[
 F=\prod_j S_j^{d_j},\quad G=\prod_j X_j^{a_j},\quad
 b=d_1=a_1+1,\quad \ell=2,\quad U=\prod_j u_j^{a_j},\quad M=1
\]
with $d_j=a_j$ for $j>1$, $S_j=X_j+Y_j$, and independent uniform $u_j$
on $[0,1]$. In both cases $M$ is the upper endpoint of the support of $U$.
Both $0$ and $M$ belong to the support, with $0<U<M$ almost surely.

\begin{theorem}[Location of the real exceptional scale]\label{thm:real-scales}
Let $R$ be any fixed real polynomial of degree at most $D-1$.
Every positive even moment $\Lcal(f_{-r}^{\,m})$ is positive at every real
$r$. For each odd $m\ge1$ there is exactly one real zero $r_m(R)$, and it
is simple. As $m$ tends to infinity through odd integers,
\[
 \frac{r_m(R)}m\longrightarrow\frac{w_b}{bM},\qquad
 w_b=\min_{v>0}\{v+b^b e^{v-b}v^{1-b}\}.
\]
The convergence is uniform on bounded sets of coefficients of $R$ for the
fixed family and degree. For $R=0$ the root is algebraic and satisfies
\[
 r_m(0)>\frac{(b-1)m+\ell}{bM}.
\]
Consequently $\Lcal(f_{\xi}^{\,m})>0$ for all $\xi\in[-T,0]$, $R=0$, and
positive integers $m$ with $(b-1)m+\ell\ge bMT$.
\end{theorem}
\begin{proof}
The factorial functional integrates against the strictly positive
weight $\exp(-\sum x_i)$ on the positive orthant. Even powers have
positive integral since the leading form $F$ is nonzero. For odd $m$
the derivative in $r$ is $-mb\Lcal(G f_{-r}^{\,m-1})<0$, since $G>0$
in the open orthant. The polynomial in $r$ has odd degree $m$ and
negative leading coefficient, which proves existence, uniqueness and simplicity.

First set $R=0$. In simplex radial coordinates $x_i=s t_i$ the moment,
up to a positive factor independent of $r$, is
\[
 \mathbb E[(X_m-brU)^m],\qquad X_m\sim\operatorname{Gamma}((b-1)m+\ell,1),
 \quad X_m\ \text{independent of }U .
\]
Indeed $f_{-r}=s^{b-1}(s-brU)$ and the Jacobian contributes $s^{d-1}$.
For the paired family use $X_j=S_j u_j,\ Y_j=S_j(1-u_j)$ in the original
variables, factor $\prod_j S_j^{a_j}$ from $f_{-r}$, and integrate out
all radial variables except $S_1$. Its Jacobian contributes $S_1$,
giving the same identity with $\ell=2$.

Put $\sigma=(b-1)m+\ell$. For $a<\sigma$ the power series
\[
 \mathbb E[e^{z(X_m-a)}]
 =\exp\!\left((\sigma-a)z+\sigma\sum_{j\ge2}z^j/j\right)
\]
has strictly positive coefficients in every positive degree.
At $r=\sigma/(bM)$ one has $a=brU<\sigma$ almost surely. The moment
is therefore positive there, proving the strict bound and the interval
cutoff by monotonicity for odd $m$. The root is algebraic for $R=0$ since
the factorial moment polynomial has rational coefficients.

For the limit take $r=mt$ with fixed $t>0$ and replace the Gamma radial
variable by $mv$. After division by a common positive factor, the positive
and negative contributions for odd $m$ are the $m$th powers of the $L^m$
norms of $e^{-v}v^{b-1}(v-btu)_\pm$ against
$v^{\ell-1}dv\,d\mathbb P_U(u)$, where $x_\pm=\max(\pm x,0)$.
Each function lies in $L^1\cap L^\infty$, and its $L^m$ norm tends to its
essential supremum. This follows from the $L^1$ and $L^\infty$ bounds above
and a positive-measure set near its supremum below. By the support endpoints
and continuity, the two suprema are respectively
\[
 P=b^be^{-b},\qquad N(t)=\max_{v>0}e^{-v}v^{b-1}(btM-v)_+.
\]
The maximum for $N(t)$ is attained. Rearrangement gives $N(t)<P$ if
$btM<w_b$, and $N(t)>P$ if $btM>w_b$. The minimum defining $w_b$ is
attained since its defining function tends to infinity at both endpoints.

For general $R$, substitute $x=my$ in the full orthant integral and remove
$m^{Dm+n}$, where $n$ is the number of variables. The positive and negative
norms now use Lebesgue measure and the two parts of
\[
 e^{-\sum y_i}\{F(y)-btG(y)+m^{-D}R(my)\}.
\]
The weighted perturbation has $L^1$ and $L^\infty$ norms $O_R(1/m)$ by
the degree bound, uniformly for bounded coefficients. By interpolation its
$L^m$ norm satisfies the same bound, and taking positive or negative parts
is $1$-Lipschitz. In the simplex case the unperturbed suprema on the full
orthant are exactly $P,N(t)$. In the paired case both are multiplied by
$\prod_{j>1}\max_{v\ge0}e^{-v}v^{a_j}>0$. Thus the strict sign comparison
on either side of $w_b/(bM)$ persists uniformly for large odd $m$.
Bracketing the unique zero gives the stated convergence.
\end{proof}

For a nonzero perturbation the first root may be negative: for $d=2,q=1$
and $R=-6S^2$ it is $r_1=-4$, whereas $r_1(0)=8$. At $m=301$ the exact
intervals for $r_m/m$ are $(5.490267,5.490268]$ and
$(5.540612,5.540613]$, respectively. Both have limiting slope
$5.567285\ldots$. For one pair with $a_1=1,R=0$ the corresponding interval
is $(1.127681,1.127682]$ and the limiting slope is $1.121542\ldots$.
The ancillary script \texttt{verify\_scales.py} evaluates moment polynomial
signs by clearing rational denominators. For the examples the angular
moments are $(k!)^2/(2k+1)!$ on the simplex and $1/(k+1)$ on the cube.
The decimal slopes are numerical evaluations of the minimum in the theorem.

\section{Eventual nonvanishing at complex parameters}\label{sec:complex}
\begin{lemma}[Algebraic specialization of moment equations]\label{lem:specialization}
Let a polynomial family $f_\theta$ be defined over $\Qbar$ on an affine
finite-type parameter space, and let $U$ be a Zariski-open subset defined
over $\Qbar$. If no $\Qbar$-point of $U$ has all its positive factorial moments zero,
then no $\C$-point of $U$ does. More strongly, if every $\Qbar$-point of
$U$ has only finitely many zero positive factorial moments, the same is
true of every $\C$-point of $U$.
\end{lemma}
\begin{proof}
A hypothetical complex point lies in a principal affine open contained in
$U$. Adjoin an inverse to its defining nonvanishing polynomial. For the
first assertion take all positive indices; for the second take the infinite
set $Z$ of zero-moment indices of this particular complex point. The
moment polynomials with these indices generate an ideal in the resulting
finitely generated $\Qbar$-algebra. The complex point makes it proper.
The weak Nullstellensatz gives a $\Qbar$-valued point of its zero set,
satisfying the same open condition and every equation indexed by $Z$.
This contradicts the corresponding hypothesis. The ideal is finitely
generated even when $Z$ is infinite. Neither the generators nor the
eventual-nonvanishing threshold need be uniform in the parameter.
\end{proof}

\begin{theorem}\label{thm:complex}
The odd-degree family \eqref{eq:odd-family} has eventually nonzero factorial
moments for every $\xi\in\C$. The elliptic family
\eqref{eq:elliptic-family} has eventually nonzero factorial moments for
every $\xi\in\C\setminus E_{n-3}$, with zero included. For
$3\le n\le103$ this holds for every complex scale.
Analogous conclusions hold for the block-separable families when each scale
lies outside its indicated finite algebraic exception set.
\end{theorem}
\begin{proof}
For the odd-degree family all algebraic scales give a nonzero limit by
Theorem~\ref{thm:odd-family}, including zero. Apply
Lemma~\ref{lem:specialization}, allowing the coefficients of $R$ as additional
parameters. For the elliptic family at a nonzero scale outside $E_{n-3}$,
at least one specialized remainder coordinate is nonzero. After clearing
powers of $\xi$, invert that coordinate and $\xi$. At every algebraic point
in this open set, scalar comparison and Theorem~\ref{thm:radial} give a
nonzero limit. Apply the stronger assertion of the lemma, since a nonzero
limit gives eventual nonvanishing at every algebraic point. At $\xi=0$ the radial limit is directly
the simplex volume, for arbitrary complex $R$. The block argument uses the
product of the selected nonvanishing conditions and Corollary~\ref{cor:block-family}.

In the odd-degree case as well, use the stronger assertion of the lemma.
The lower coefficients are parameters in a finite-dimensional affine
space for each fixed degree. No power-closure argument is needed for
this stronger conclusion.
\end{proof}

\begin{remark}
The specialization theorem does not show that the limiting exponential
period is nonzero for every transcendental scale. Its conclusion concerns
the polynomial moment equations. It transfers finiteness of their zero set
without providing an effective threshold or a nonzero leading asymptotic
coefficient. Example~\ref{ex:zero-leading} illustrates why these conclusions
must be distinguished.
\end{remark}

\section{General transfers, verification, and remaining problems}
\begin{proposition}[A finite exceptional set for each slicing exponent]
\label{prop:transfer}
Suppose a triangular phase satisfies Paper V's scalar comparison and has
a Laurent Stokes basis with $h=1/z$ reduction regular at $h=0$, specializing
to its Jacobian quotient. Let $\ell$ be a barycentric linear form which is
nonzero at at least one critical point. For each $k\ge0$, the integral
$\int_T\ell^k e^{\xi q}$ is nonzero for all but finitely many
$\xi\in\Qbar^\times$.
\end{proposition}
\begin{proof}
The Jacobian class of $\ell^k$ is nonzero, by evaluation at that critical
point. Thus its polynomial remainder vector is not identically zero in
$h$. Outside the finite common-zero set its specialization is nonzero;
apply scalar comparison. A hypothetical exceptional parameter would only
be a failure of this certificate, not a proven zero of the integral.
\end{proof}

The characteristic-five theorem adds a uniform arithmetic certificate for
all exponents to this finite-exception argument. More generally, in good
characteristic $p$, multiplication by a $p$th power commutes with the
twisted derivatives. An invertible induced matrix and nonzero initial
vectors for exponents $0,\ldots,p-1$ give an all-exponent nonexactness test.
It must be proved in the actual free twisted quotient; multiplication by an
arbitrary amplitude need not descend.

\paragraph{Verification.}
Run the exact script from the repository root:
\begin{verbatim}
python3 scripts/check_comparison_factorial.py \
    --max-k 100 --output .build/comparison-factorial.json
\end{verbatim}
It checks the two-coordinate mod-five matrix, its unit determinant and five
initial vectors, the integer recurrence against direct normal forms, all 101
finite gcds, affine Jacobians and low-degree normalization identities, and
related Paper V examples. The tests use exact arithmetic, not oscillatory
quadrature. The finite range in Proposition~\ref{prop:finite} is
computational; Theorem~\ref{thm:modfive} is an all-exponent proof.

\paragraph{Boundaries.}
The explicit families do not establish unrestricted FC$(n)$, arbitrary
flat-top phases, or unrestricted simplex exponential nonvanishing. Neither
does a zero leading radial limit disprove FC:
Proposition~\ref{prop:first-correction} gives the next coefficient, and
Theorem~\ref{thm:complex} gives a separate specialization argument.
Uniform emptiness of every $E_k$ and nonvanishing for general coupled
angular phases remain open. The companion simplex candidate
\cite{SimplexCandidate} records these distinctions and a counterexample to
the overly broad positive-amplitude induction. The multicolumn project is
separate from the product argument of Corollary~\ref{cor:block-family}.

\paragraph{AI assistance and responsibility.}
OpenAI ChatGPT and Anthropic Claude were used for proof exploration,
drafting, symbolic checks, and adversarial review. OpenAI Codex assisted with the exceptional-scale proof and the verification of its examples in this revision. They are not authors.
The authors are responsible for the statements, proofs, citations, and
remaining errors. Compilation and finite certificates do not constitute
independent peer review or formal verification.

\end{document}